\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Finite-fold representations with local points and a biquadratic coordinate},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries Finite-fold representations with local points\\and a biquadratic coordinate}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 25 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct a computable totally real multiquadratic
extension whose ring of integers admits finite-fold representations
in three, four or five variables by one equation of degree 84.
The same construction works over the rings of integers of
all its finite extensions. If all but the last variable are
ordinary integers, degree 36 suffices and the last coordinate
generates a biquadratic field. Two separate square tests
control which inputs acquire solutions, while their sum records
both roots in one coordinate. Every input has smooth real and
integral local points.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying few-variable equations and their
extensions and supplied earlier manuscripts. OpenAI's Codex
agents developed the mathematical arguments, wrote the text
and ran finite checks. The deductions here have not undergone
external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

The preprint of Sun and Xie~\cite[Theorem~1.1]{SX} concerns
five ordinary integers or three arbitrary integers with a
nonnegative fourth coordinate. Here the last coordinate
is an algebraic integer in an infinite extension. In this
setting even an input having no global solution can be made
soluble over every completion of \(\Q\), with integral
coordinates at all finite primes.

The construction of \cite[Section~626]{Comp120} combines two
cubic tests. We use quadratic tests and show that their
roots arise at distinct stages. This gives a totally real
field and a smaller degree for the last coordinate. The
one-root construction in \cite[Sections~631--632]{Comp120}
has smaller degrees but a local obstruction over \(\Z_3\).
We leave the ordinary three- and four-integer problems open.

\begin{definition}
Use a computable enumeration of programs and let \(W_j(e)\)
be the set of distinct natural numbers printed by program
\(j\) on input \(e\), with \(0\in\mathbb N\). In a fixed
computable algebraic closure, effective Northcott means
that one can list the elements of a field up to any rational
bound on absolute multiplicative height.
Write \(\mathcal O_{EL,S}\) for the union of the rings of integers
of the finite layers of \(EL/E\), with denominators allowed at the
places above the finite set \(S\) of finite places of \(E\).
For \(r\ge3\) define
\[
 h=\min\{a\in\mathbb Z_{\ge0}:r-1\le4\cdot 2^a\},\qquad D=4^h.
\]
In particular \(D=1\) for \(r=3,4,5\).

\end{definition}
\begin{restated}{th:field120f}

There exists one computable totally real Galois extension
\(L/\mathbb Q\) with group \(\prod_{\mathbb N}C_2\).
For every number field \(E\), the field \(EL\) has effective
Northcott. Membership in \(EL\) and in \(\mathcal O_{EL,S}\) is
decidable. Given \(E,S,r\) as above, one can compute a polynomial
with integer coefficients in \(j,e\) and \(r\) unknowns, of total
degree \(84D\) in the unknowns and monic of degree four in the
last unknown \(z\), with the following properties.
\begin{enumerate}
\item For every
\(\mathcal O_L\subseteq R\subseteq\mathcal O_{EL,S}\) and
\(j,e\in\mathbb N\), the \(R\)-points partition into nonempty
finite sets indexed by the distinct outputs of \(W_j(e)\).
The set for a given output is computable if membership in \(R\)
is decidable. Each such set contains a point with the first
\(r-1\) coordinates in \(\mathbb Z\) and \(z\) in \(\mathcal O_L\).
\item For fixed first coordinates in \(\mathcal O_{E,S}\),
either no \(z\) in \(\mathcal O_{EL,S}\) works or exactly four do.
In the latter case \(E(z)/E\) is biquadratic. For ordinary integral
first coordinates, these four roots are conjugate totally real
algebraic integers of absolute degree four. In particular there
is no ordinary integral point.
\item Each fibre is geometrically integral, smooth at every
\(\mathcal O_{EL,S}\)-point and has smooth points over
\(\mathbb R\) and over \(\mathbb Q_p\) with coordinates in
\(\mathbb Z_p\) for every prime \(p\).
\end{enumerate}
On the same \(L\) there is a second polynomial of degree \(36D\)
in the unknowns with the same conclusions when the first \(r-1\)
coordinates are restricted to \(\mathcal O_{E,S}\) throughout,
or further to ordinary integers. The last coordinate may still
range over any of the indicated rings.
\end{restated}

The role of the last coordinate is illustrated in
Figure~\ref{fig:two}. With \(r=4\), we have \(h=0\)
and \(D=1\). The two radicands have degree 42 in the
common ring and 18 in the mixed domain. Squaring their
weighted difference gives the respective degrees 84 and 36.
\begin{figure}[ht]
\centering
\(\begin{tikzcd}[column sep=huge,row sep=large]
 & E(\sqrt{D_1},\sqrt{D_2})=E(z) &\\
 E(\sqrt{D_1})\arrow[ur,hook]&&E(\sqrt{D_2})\arrow[ul,hook]\\
 &E\arrow[ul,hook]\arrow[ur,hook]&
\end{tikzcd}\)
\caption{With ground-field first coordinates, the two
square roots occur at different steps of the tower.
The element \(z=\sqrt{D_1}+\ell\sqrt{D_2}\)
has four distinct conjugates.}\label{fig:two}
\end{figure}

\section{The curves and the input families}

\subsection{Conjugate pairs}
On a smooth projective geometrically integral curve \(C\) of genus
at least three over a number field \(J\), fix affine coordinates on
an affine open and allow finitely many denominator places.
Only finitely many quadratic extensions of \(J\) give a new integral
point there, away from those places, whose conjugate pair
\(P+P'\) has \(h^0=1\) over the algebraic closure. Indeed work in the symmetric
square. After translating the Abel image \(W_2\) into the Jacobian,
Faltings' theorem~\cite{Faltings101} gives a finite union of
abelian translates for the closure of the indicated images.
No abelian surface translate can occur, since it would be all
of \(W_2\), whose differences generate the Jacobian. Above a
general point of each elliptic translate the Abel map has a
rational inverse, since a divisor with \(h^0=1\) is the only
member of its linear system. Some coefficient of the product
of the two generic affine linear forms evaluated at \(P,P'\)
is nonconstant there, since those coefficients determine the
unordered pair. It takes integral values away from the fixed
places. Siegel's theorem~\cite[\S1]{ABP} gives finiteness since a nonconstant function on
an elliptic curve has a pole. Enlarge the set of places if
necessary to use affine coordinates integral over the ring
generated by that function. The remaining images have only
one preimage of the indicated kind apiece.

For a prime \(\kappa>5\) use the curve
\[
                   Z^2=T(T^a+\kappa).
\]
Its integral points outside any fixed finite set of places of
a number field can be listed by the hyperelliptic bound
of B\'erczes, Evertse and Gy\H{o}ry~\cite[Theorem~2.2]{BEG},
since the polynomial is separable of degree \(a+1\ge3\).
For \(a=6\) the genus is three. Conjugates with distinct \(T\)
give independent canonical evaluations by \(dT/Z,T\,dT/Z\),
also at finite branch points, so \(h^0=1\) by Riemann--Roch.
Thus only finitely many quadratic extensions add a point with
\(T\notin J\). For \(a=2\) we need no such assertion, because
\(T\) in our tests already belongs to \(E\).

\subsection{Separating the labels}

We use the family construction of \cite[Section~626]{Comp120}.
An entry is a tuple \((E,S,r,a)\) as above with \(a=2\)
or \(6\), and we enumerate all entries. Write \(F=\Q(\zeta_3)\).
For \(m\ge3000\) the polynomial \(f_m(U)=U^3-mU^2-(m+3)U-1\)
has no rational root and has discriminant \((m^2+3m+9)^2\).
Its splitting field \(K_m\) is cyclic cubic, and distinct
labels in this range give distinct fields by the
classification proved by Hoshi~\cite{Shanks118,Hoshi118}.
Put \(D(m)=m^2+3m+9\) and
\(\lambda=3\zeta_3\), so \(D(m)=(m-\lambda)(m-\bar\lambda)\).
For the \(i\)-th entry let \(N_i^*\) be the normal closure of
\(E_i F\) over \(\Q\). We choose positive integers \(M_i,H_i\)
and a prime \(p_i^*>5\) such that the labels
\begin{equation}\label{eq:family119}
                      m=M_i+H_i u^2,\qquad u\in\mathbb N,
\end{equation}
have the following properties.
\begin{enumerate}
\item \(p_i^*\) is unramified in \(N_i^*\),
ramified in every \(K_m\) of family \(i\) in the range
\(m\ge3000\), and unramified in all the other families.
\item For each cyclic cubic subfield of \(N_i^*\) over
\(\Q\) there is a prime inert in that subfield and
split completely in every \(K_m\) in family \(i\).
\end{enumerate}
These conditions separate different families even after
compositum with the current radical extension.

For the inductive choice keep the square classes
\[
     \delta_i=(\lambda-M_i)/H_i,\qquad
     \bar\delta_i=(\bar\lambda-M_i)/H_i
\]
jointly independent in \(F^\times/F^{\times2}\).
Given the earlier families, take \(p_i^*\) split in \(F\)
such that all the previous classes reduce to nonsquares
at a place above it. Chebotarev gives such primes in the
multiquadratic extension by simultaneous sign change.
One can apply it over \(F\) and keep only degree-one
primes. Avoid the preceding constants, their prime supports,
all earlier auxiliary primes of this construction and the
primes ramified in \(N_i^*\). Thus \(D(m)\) is a unit at
\(p_i^*\) for every earlier family, since its vanishing
would make one of those nonsquares a square.

For each cyclic cubic subfield of \(N_i^*\) choose a
different fresh prime greater than three inert in it.
Require \(m\equiv-3/2\) at these primes. This is a split
specialisation since \(f_{-3/2}(1)=0\) and \(D(-3/2)=27/4\)
is a unit there. At \(p_i^*\) require \(p_i^*\Vert D(m)\)
by prescribing a lift of one simple root modulo \((p_i^*)^2\).
At each earlier \(p_j^*\) require \(m\equiv0\), giving
a unit discriminant. Let \(H_i\) be a common multiple
of these moduli. At another fresh prime \(v_i>5\) split
in \(F\), avoiding \(H_i\) and every earlier square-class
support, impose \(v_i\Vert D(M_i)\). Take \(M_i\ge3000\)
by the Chinese remainder theorem satisfying this additional
requirement and all the requirements on \(m\).
At the two places over \(v_i\) the new pair of square
classes has valuation vectors \((1,0),(0,1)\) in some
order. This proves the induction.
Finally \(p_i^*\Vert D(m)\) forces ramification.
Locally \(f_m(Z+\zeta_3)\) is Eisenstein when
\(m\equiv3\zeta_3\), since \(f_m(\zeta_3)=m-3\zeta_3\)
and \(f_{3\zeta_3}(Z)=(Z-\zeta_3)^3\).
Use the conjugates in the other case. Unit discriminant
elsewhere at the prescribed primes gives unramifiedness.
This proves both assertions.

\section{Two successive quadratic extensions}
\begin{theorem}\label{th:field120f}
There exists one computable totally real Galois extension
\(L/\mathbb Q\) with group \(\prod_{\mathbb N}C_2\).
For every number field \(E\), the field \(EL\) has effective
Northcott. Membership in \(EL\) and in \(\mathcal O_{EL,S}\) is
decidable. Given \(E,S,r\) as above, one can compute a polynomial
with integer coefficients in \(j,e\) and \(r\) unknowns, of total
degree \(84D\) in the unknowns and monic of degree four in the
last unknown \(z\), with the following properties.
\begin{enumerate}
\item For every
\(\mathcal O_L\subseteq R\subseteq\mathcal O_{EL,S}\) and
\(j,e\in\mathbb N\), the \(R\)-points partition into nonempty
finite sets indexed by the distinct outputs of \(W_j(e)\).
The set for a given output is computable if membership in \(R\)
is decidable. Each such set contains a point with the first
\(r-1\) coordinates in \(\mathbb Z\) and \(z\) in \(\mathcal O_L\).
\item For fixed first coordinates in \(\mathcal O_{E,S}\),
either no \(z\) in \(\mathcal O_{EL,S}\) works or exactly four do.
In the latter case \(E(z)/E\) is biquadratic. For ordinary integral
first coordinates, these four roots are conjugate totally real
algebraic integers of absolute degree four. In particular there
is no ordinary integral point.
\item Each fibre is geometrically integral, smooth at every
\(\mathcal O_{EL,S}\)-point and has smooth points over
\(\mathbb R\) and over \(\mathbb Q_p\) with coordinates in
\(\mathbb Z_p\) for every prime \(p\).
\end{enumerate}
On the same \(L\) there is a second polynomial of degree \(36D\)
in the unknowns with the same conclusions when the first \(r-1\)
coordinates are restricted to \(\mathcal O_{E,S}\) throughout,
or further to ordinary integers. The last coordinate may still
range over any of the indicated rings.
\end{theorem}

\begin{proof}
We construct both versions together. In the first version write
\(a=6\) and in the second write \(a=2\). We call a choice of
\((E,S,r,a)\) an entry. At a finite stage \(B\) denotes the
current multiquadratic field over \(\mathbb Q\), initially
\(\mathbb Q\). The upper ring for the last coordinate at that
stage is \(\mathcal O_{EB,S}\). For \(a=6\) it is also the domain
of all preceding coordinates. For \(a=2\) those coordinates
are confined to \(\mathcal O_{E,S}\).

\emph{Labels and test polynomials.}
We use the separating progressions of \eqref{eq:family119} for
the entries in order of assignment. Recall that
\[
 f_m(U)=U^3-mU^2-(m+3)U-1,\qquad
 m=M_i+H_i u^2\quad(u\in\mathbb N),\quad M_i\ge3000.
\]
The splitting fields \(K_m\) are distinct cyclic cubic fields
for distinct labels \(m\) in this range~\cite{Shanks118,Hoshi118}.
With \(N_i^*\) the normal closure of \(E_i(\zeta_3)\), the
progressions guarantee a prime unramified in \(N_i^*\) and
every other family, ramified in every \(K_m\) of family \(i\).
Each cyclic cubic subfield of \(N_i^*\) also has an inert prime
that splits in every \(K_m\) of family \(i\). We use only these
two properties. The construction there permits multiplying
\(H_i\) by any positive integer square.

When assigning entry \(i\), take distinct fresh primes
\(c_1,c_2,\kappa>5\), unramified in \(B\) and all the normal
closures \(N_j^*\) assigned so far, and distinct from all
earlier such primes. Suppress the entry index in local notation.
Choose a prime \(\ell\) outside the denominator support, greater
than \(10^6 D^4\) and distinct from the three primes, and put
\[
        N=\ell\kappa(10^6 D^4)!,\qquad
        M=\prod_{p\ \mathrm{below}\ S}p.
\]
In the two tests \(c=c_1,c_2\), take the product \(G_{c,m}\)
given below and the following substitutions, with
\(t\ge0\) and \(P\) chosen separately for each test.
\begin{equation}\label{eq:tests120f}
\begin{aligned}
 G_{c,m}(X,Y)&=\prod_{f_m(\rho)=0}
   \big((X+Y\rho+N\rho^2)^2+cN^2\big),\\
 u_m&=1+N(m^3+t),\qquad h_m=G_{c,m}(u_m,0),\\
 d^0_m&=h_m(1+\kappa^{a-1}N^{2a}h_m^a),\qquad
 A_m=NP\big(1-d^0_m(Mm)^2\big),\\
 H_c&=G_{c,m}(u_m+A_m x,A_m\eta),\\
 T_c&=\kappa N^2H_c,\qquad
 d_c=H_c(1+\kappa^{a-1}N^{2a}H_c^a).
\end{aligned}
\end{equation}
These are integer polynomials by symmetry. We have \(A_m\ne0\)
since \(h_m\ge u_m^6>1\). The test \(y^2=d_c\) gives
\((T,Z)=(T_c,\kappa Ny)\) on the curve, and conversely
\(y=Z/(\kappa N)\) is integral away from \(S\) whenever the
arguments are, by monicity.

Choose \(t\) so that \(h_{M_i}\) is a regular value of
\(G_{c,M_i}\). There are finitely many
critical values since the differential vanishes identically
along each component of the critical locus in characteristic zero. Choose \(P>5\) outside
\(MNc\kappa\) so that \(f_{M_i}\) stays separable,
\(G_{c,M_i}=h_{M_i}\) is smooth in the affine plane modulo \(P\),
and \(d^0_{M_i}\) is a nonzero square modulo \(P\). Avoiding
finitely many bad primes and splitting in the quadratic
extension, if nontrivial, achieves this. Use different primes
\(P\) for the two tests and multiply \(H_i\) by the square of
their product, so that \(m\equiv M_i\) at both.

We next give a finite
effective list of labels and pairs \(x,\eta\) over a given
number field \(J\) above a fixed \(T\ne0\). In detail, put
\(h'=T/(\kappa N^2)\) and clear its denominator by an integer
\(C>0\). A lift over any finite extension forces
\[
                  \frac{C(h'-h_m)}{1-d_m^0(Mm)^2}
\]
to be integral everywhere in \(J\). Away from \(S\) this
follows from \eqref{eq:tests120f}, and at \(S\) the denominator
is a unit. For large \(m\) this is nonzero with all conjugates
of modulus less than one, with an effective threshold since
\(h_m\ge u_m^6\). For each remaining \(m\), the six affine
linear factors of \(G_{c,m}=h'\) are units outside a fixed
finite set in a splitting field. Each parallel pair differs by
\(2N\sqrt{-c}\), so the effective unit equation~\cite[Theorem~1]{GY36}
lists the two factors. Two different slopes recover \(X,Y\).

For \(a=6\), only finitely many quadratic extensions of \(J\)
can add a lift above any such fixed \(T\). Indeed a lift requires
\(h'\equiv h_m\) at every place over \(P\). The projective sextic has three ordinary nodes at infinity,
in both characteristic zero and the specified reduction.
Indeed in the chart \(Y=1\) the two factors through
\([-\rho:1:0]\) have distinct linear parts
\(X+\rho+(N\rho^2\pm N\sqrt{-c})W\) in homogeneous
coordinates \([X:Y:W]\). The other four factors are
units there. There are no affine singularities in
characteristic zero. One would reduce either to a
forbidden affine singularity or to one of those nodes.
In the latter chart the two first derivatives have
invertible Jacobian at the reduced node. Over a finite
local extension containing both points there is a unique
critical lift in that residue class, already supplied by
the node at infinity. This excludes an affine singularity.
The sextic is geometrically integral. It has no repeated
component and any two complementary groups of components
would have intersection number at least five, whereas
the three nodes contribute at most three.

The normalisation has genus \(10-3=7\). Write \(G_X\)
for the partial derivative in affine coordinates.
The differentials \(X^iY^j\,dY/G_X\), \(i+j\le2\),
are regular. On the smooth affine part use
\(dY/G_X=-dX/G_Y\). At each branch at infinity
\(1/Y\) is a uniformiser, \(X,Y\) have at most simple
poles and \(G_X\) has pole order four. Indeed the two
parallel factors differ by a nonzero constant, their
product has order four since the other four factors
have simple poles and \(h'\ne0\), and precisely one
of the two has positive order. Differentiating that
factor gives the unique term of pole order four.
Thus the displayed forms separate any three distinct
affine points in the sense of independent evaluations,
using products of two affine lines.
By Riemann--Roch the conjugate pair has \(h^0=1\). Apply the quadratic finiteness
argument above. We may impose \(\eta=0\) in any of these lists.

\emph{Distributing the coordinates.}
Choose a rational prime \(b>5\) unramified in \(E(\sqrt{-1})\).
For \(k\ge1\), let \(V_1(w)=w\). To form \(V_k\) for \(k>1\),
divide the ordered variables into two groups of sizes
\(i=\lceil k/2\rceil\) and \(k-i\) and put
\[
                  V_k=V_i^4+bV_{k-i}^4 .
\]
Every integral lift, away from \(S\), of a fixed value under
one step \(U^4+bV^4=t'\) can be listed in any given finite
layer. For \(t'\ne0\), split the four linear factors and invert
the finite supports of their determinants, coefficients and
\(t'\). Normalising a linear dependence between any three
by the third factor gives a unit equation, determining the
direction, with at most four possible scalars. This smooth plane
quartic has genus three and canonical series given by lines.
Consequently only finitely many quadratic extensions add such
a lift. For \(t'=0\) the only lift in the entire tower is
\((0,0)\). Indeed \(X^4+b\) is Eisenstein over \(E(\sqrt{-1})\)
at a place above \(b\), and adjoining a root there gives a cyclic
extension of degree four. No such extension occurs in the
compositum with a multiquadratic field.

Use \(n_0=\min(4,r-1)\) slots, in the order
\(x_1,x_2,\eta_1,\eta_2\) for the two tests, setting absent
slots to zero. Distribute the \(r-1\) arguments in nonempty
groups among the slots, with sizes differing by at most one.
In each slot apply \(V_k\) to its own group of size \(k\).
The largest resulting degree is \(D\), since the deepest
leaf of a tree with \(k\) arguments has depth
\(\lceil\log_2 k\rceil\). In particular, setting all but
one variable to zero along the leftmost branch of each
\(x\)-slot permits \(x=w^D\) by taking a suitable power for
that remaining variable.

Denote the two values of \(d_c\) after these substitutions by
\(D_1,D_2\). Our equation is
\begin{equation}\label{eq:four120f}
          (z^2-D_1-\ell^2D_2)^2-4\ell^2D_1D_2=0 .
\end{equation}
Its four roots are the sums \(\alpha_1+\ell\alpha_2\),
\(\alpha_i^2=D_i\). In the upper ring each \(D_i\equiv1\bmod
\ell\) at places above \(\ell\), since \(\ell\mid N\). The
two first roots have distinct reductions and the second roots
are integral there. Thus the four sums are distinct. From
any solution in the upper ring we recover unique roots in
the same field by Galois invariance, and they belong to the
upper ring by monicity. We make no integrally closedness
assumption on intermediate rings.

\emph{Maintaining the quadratic conditions.}
At each extension step we will adjoin \(\sqrt{\nu}\) for
a positive rational integer \(\nu\) with an odd valuation at a
fresh prime \(p_s\). This prime will be unramified in \(B\)
and all active normal closures \(N_i^*\), and distinct from
all active \(c_{1,i},c_{2,i},\kappa_i\).
For every active entry \(i\), the three rational square
classes
\[
                    -c_{1,i},\quad -c_{2,i},\quad -\kappa_i
\]
remain independent over \(N_i^*B\). More precisely they remain
independent modulo the class of \(-c_{d,j}\) for any \(j<i\)
and \(d=1,2\). At assignment this follows by taking valuations
above the three fresh primes. At each subsequent step the
class of \(\nu\) is independent of all these classes over
the old \(N_i^*B\) by valuation at \(p_s\). The kernel on
square classes in a quadratic extension is generated by its
defining class, proving persistence. For \(j>i\), the further
class \(-c_{d,j}\) is independent of the three over \(N_i^*B\)
from the assignment of \(j\) onwards, by the same reasoning
at its own fresh prime and then at every \(p_s\).

In particular neither \(\sqrt{-c}\) nor \(\sqrt{-\kappa}\)
is present in \(E_i B\). Even after adjoining \(K_m\), an
extension of degree one or three, no linear factor defining
\(H_c\) can vanish. Also \(T^a=-\kappa\) is impossible
because \(a\) is even. Thus \(d_c\ne0\) in every actual
test and the list of successful labels in each finite layer
is finite and effective, by the curve and lift arguments
above.

\emph{Assignments and local restrictions.}
Add one entry at each stage from an effective enumeration,
starting with \(B=\mathbb Q\). When assigning entry \(i\),
choose \(h_i>0\) larger than the labels in both current
success lists. For this entry use the polynomial label
\[
               m=M_i+H_i\big(h_i+(j+e)^2+j\big)^2.
\]
No assigned label succeeds at assignment, even in one test.
The labels determine \(j,e\) uniquely by taking successive
integer square roots, and distinct families are disjoint by
ramification. Serve new distinct machine outputs for each
entry in a fair queue, at most one request per stage. A
request at label \(m\) takes two successive extension steps,
for indices \(d=1,2\), respectively.

Fix one such step serving entry \(j_0\) and test \(d\).
Call the other index \(d'\). For every active entry \(i\)
list its assigned labels \(l\ne m\) already passing test
\(d'\) in the current domain, recomputing between steps.
Use a different prime \(q\) for each listed label at each
entry, and one for an entry with empty list, then without
the condition on \(l\). Require \(q\) to split in
\(N_i^*B K_m\), to be inert in \(K_l\) when specified, and
to satisfy
\[
 \left(\frac{-c_{d,j_0}}q\right)
 =\left(\frac{-c_{d,i}}q\right)=1,\qquad
 \left(\frac{-c_{d',i}}q\right)
 =\left(\frac{-\kappa_i}q\right)=-1.
\]
Here the parentheses denote Legendre symbols.

To see compatibility, put \(J=N_i^*B\). The cyclic cubic
subfields of \(J\) lie in \(N_i^*\), since \(J/N_i^*\)
has degree a power of two. No cyclic cubic subfield of
\(K_mK_l\) involving the \(K_l\) character nontrivially
can lie in \(N_i^*\). For different families such a field
ramifies at the private ramification prime of \(i\). In
the same family it would split at the prime chosen to be
inert in that subfield. This proves the claim, since the
two distinct cyclic cubics have compositum with group
\(C_3^2\). It follows that the automorphism fixing \(K_m\)
and nontrivial on \(K_l\) extends by the identity on \(J\).
The sign requirements are compatible over \(J\) by the
square-class argument above. A served class already trivial
there is required only to split. The extensions over \(J\)
used for the cubic and quadratic conditions have coprime
degrees. Chebotarev~\cite{Cheb51} therefore supplies
arbitrarily large \(q\).

Avoid all primes ramified in the active normal closures
or in \(B\), those below the allowed denominators, all
active \(2bN\), and the discriminants of the specified
Shanks polynomials. Also avoid the primes of the served
\(A_m\) and of the discriminant and constant term of its
polynomial \(H_c(x,0)\). This polynomial has six simple
nonzero roots in characteristic zero, since the three
real roots of \(f_m\) have distinct squares and the
two shifts are imaginary. It splits modulo \(q\).

Choose a simple root modulo \(q\) and realise it by the
\(x\)-slot, setting the \(\eta\)-slot to zero. For a single
argument this is direct. Otherwise retain only one leaf in
each of the two top subtrees, always following left branches
inside each subtree. Raising the arguments to suitable powers
reduces the problem to representing a nonzero residue as
\(U^D+bV^D\). The projective diagonal curve for this value
is smooth of genus \((D-1)(D-2)/2\), and for \(q\) large the
Hasse--Weil bound exceeds the at most \(D\) points at infinity.
A nonzero leaf has nonzero derivative in the resulting
two-variable expression. Hence the arguments may be prescribed
modulo \(q^2\) so that \(q\Vert H_c\).

At the protected entry \(i\), the opposite test has
\(H_{c_{d',i}}\ne0\bmod q\) for every label and every choice
of coordinates in the residue field \(\mathbb F_q\).
Indeed each reduced Shanks root has degree one or three,
since a quadratic factor would imply a nonsquare discriminant.
The expression \(X+Y\rho+N\rho^2\) cannot equal either
of the quadratic shifts. At a listed \(l\), in test \(d\)
the shift lies in \(\mathbb F_q\) but the root has degree
three. The nonzero quadratic coefficient \(N\) again excludes
vanishing.

\emph{Finite rejection and acceptance.}
Choose the additional prime \(p_s>2^{120s}\) for step \(s\)
subject to the freshness conditions above, the same finite
avoidances as for \(q\), and splitting in the splitting field
of the served \(H_c(x,0)\). Prescribe \(p_s\Vert H_c\) by
the preceding argument. The Chinese remainder theorem gives
ordinary integral arguments for the served test satisfying
all prescriptions. Take \(\nu\) to be the resulting value of
\(d_c\), positive since each factor of \(H_c\) is positive
at real arguments. Each prescribed prime divides \(\nu\)
exactly once. The candidate \(B'=B(\sqrt{\nu})\) therefore
gives a totally ramified quadratic extension over every
place above each prescribed prime, also after adjoining any
active ground field.

For each active entry with \(a=6\) perform the following
checks over \(J=EB\) and \(J'=EB'\) with its allowed
denominators.
\begin{enumerate}
\item Reject a new point of the curve \(Z^2=T(T^6+\kappa)\)
with \(T\notin J\).
\item For each old curve point with \(T\ne0\), reject a
new pair \(x,\eta\) above that \(T\) for either test.
\item For the old pairs and assigned labels from the
preceding item, expand all slots recursively into the
equations \(U^4+bV^4=t'\) over \(J\). Retain every nonzero
right hand side reached, including those whose equation
has no solution. Reject any new solution of a retained
equation in \(J'\).
\end{enumerate}
All checks are finite and effective by the preceding bounds
and unit equations. The third check prevents new decompositions
even when the first newly soluble equation occurs strictly
inside a tree. For the zero right hand side only the zero pair
is possible. For \(a=2\) the entire tuple before the last
coordinate is in \(E\), so these checks are unnecessary.

On rejection take a larger \(p_s\), unramified also in all
composita tried at this step. For any one active entry the
quadratic extensions tried over \(J\) are pairwise distinct
by the new ramification. The lists to be protected are fixed
until acceptance. Only finitely many quadratic extensions can
fail a check, so the search terminates. This uses no effective
bound for the exceptional quadratic points. Replace \(B\) by
the first accepted \(B'\).

Write \(J\) again for the old field at a given entry.
Every newly successful individual test tuple at an assigned
label has \(T\in J\) and \(Z\notin J\). Indeed if \(Z\) were
old then \(y\) would be old, and so would all preceding
coordinates, by the checks or by their domain. At the
designated degree-one place above \(q\), the quadratic extension
given by \(Z\) is ramified. The integral value \(T(T^a+\kappa)\)
must vanish modulo \(q\), since a square root of a unit gives
at most an unramified extension at an odd prime. As
\(-\kappa\) is a nonsquare and \(a\) is even, we have
\(T\equiv0\). Hence \(H_c\equiv0\), and the residue field
in the new layer is still \(\mathbb F_q\). The local exclusions
apply even if the preceding coordinates are new.
Thus only index \(d\) may acquire tuples at this step, and
it acquires none at the protected labels.

In counting newly successful tuples here, include new
witnesses for labels which were already successful. Consequently
a simultaneous solution can first occur, or a further solution
can appear, only for the served label. The served two steps
do give a new simultaneous solution with ordinary integral first
coordinates, since both prescribed square roots are integral
and new at their respective steps. Each output receives exactly
the solutions appearing over its two steps in the upper domain.
These sets are finite and can be listed by simulation up to the
given output. Their intersections with the claimed smaller
domains remain nonempty by the prescribed solution. This applies
also to rings with no decision procedure for membership, with
no assertion then of an effective intersection.

\emph{The field and the degree of the last coordinate.}
There are infinitely many accepted steps, for instance by
serving a program with infinitely many outputs. The union
\(L\) of the fields \(B\) is totally real and has the indicated
Galois group by independence of the successive classes.
Every solution appears in a finite layer. To see that the
Northcott bound is effective after assignment, take
\(\xi\in EB'\setminus EB\) and let \(\sigma\) be the nonidentity
automorphism of \(EB'/EB\). Then
\((\xi-\sigma\xi)^2=\nu w^2\) for some \(w\in (EB)^\times\).
At every place of \(EB\) over \(p_s\) this has odd valuation,
possibly negative. The sum of the positive and negative parts
of the normalised local logarithms is twice the absolute
logarithmic height, so
\[
       \log p_s\le 2h_{\rm abs}((\xi-\sigma\xi)^2)
                    \le 8h_{\rm abs}(\xi)+4\log 2.
\]
Thus a computable finite layer suffices at each height.
In that layer an element of
degree \(d\) and height at most \(C\) has primitive minimal
polynomial with coefficients of modulus at most \(2^d C^d\),
by expansion into linear factors. This gives enumeration by
finite search. For membership take a height bound for the
element being tested and check integrality away from \(S\)
in the resulting layer when applicable.

Suppose that all the preceding coordinates are in
\(\mathcal O_{E,S}\). Both \(D_i\) belong to \(E^\times\).
Neither square root belonged to the layer at assignment,
and their first layers of occurrence over \(E\) are distinct,
since only one index can acquire a tuple at any step.
The two quadratic extensions over \(E\) are therefore
distinct. Separation in \eqref{eq:four120f} gives
\(E(z)=E(\alpha_1,\alpha_2)\), a biquadratic extension.
All four sums lie in the upper ring. At ordinary integer
arguments the two \(D_i\) are positive rational integers.
The resulting four roots are totally real algebraic integers,
and the degree over \(\mathbb Q\) is at least that over
\(E\), hence exactly four.

\emph{Geometry, degree and local solutions.}
In characteristic zero, over the algebraic closure, the
radicand of each test has a simple factor. Indeed the six
simple nonzero roots at \(\eta=0\) remain simple on a
one-variable section \(x=w^D\), and the second factor of
\(d_c\) is one at those roots. As the two variable sets are
disjoint, the two square classes are independent even over
the rational function field with algebraically closed
constants. The four sums are generically distinct by their
separation at ordinary integral arguments. Thus the monic
polynomial \eqref{eq:four120f} is absolutely irreducible.
Its derivative in \(z\) is nonzero at each upper-ring point.
The maximum degree of the \(D_i\) is \(6(a+1)D\), as is seen
by varying a deepest leaf alone in a slot of maximum size.
In an \(\eta\)-slot the leading coefficient contains the
nonzero product of the squares of the Shanks roots.
The top terms of \((D_1-\ell^2D_2)^2\) cannot cancel because
of disjoint variables, giving total degree \(12(a+1)D\).

Real points follow by taking the first coordinates zero.
At a prime dividing \(A_m\), take all arguments of this test
zero. If \(p\mid N\), then \(d_c\equiv1\bmod N\), which
suffices even at two since \(8\mid N\). For \(p=P\) use the
nonzero square specified at \(M_i\). At any remaining prime
dividing \(A_m\) we have \(d_c=d_m^0\equiv(Mm)^{-2}\bmod p\).
All these values have integral square roots locally.

At a prime not dividing \(A_m\), we have \(p>10^6D^4\).
Set \(\eta=0,\ x=w^D\), and write \(H=H_c(w^D,0)\).
Then \(H\) has degree \(6D\) modulo \(p\). The polynomial
\(H(1+\kappa^{a-1}N^{2a}H^a)\) is not a square over
\(\overline{\mathbb F}_p\). Otherwise each \(H-u\) for
the \(a\) distinct nonzero roots of
\(1+\kappa^{a-1}N^{2a}u^a\) would be a square by coprimality.
Two nonconstant polynomial squares cannot differ by a
nonzero constant. The double cover has smooth projective
model of genus at most \(21D-1\), with at most \(42D\)
points above the finite zeros, counted using the multiplicity
bound, and at most two over infinity. Since
\(p+1-42D\sqrt p>42D+2\), Hasse--Weil gives a nonzero square
value. Lift the arguments to ordinary integers and the
square root by Hensel's lemma. The two tests use different
arguments, so the choices can be made simultaneously.
At these ordinary arguments the four sums are distinct
in characteristic zero, giving the required smooth points.
\end{proof}

\begin{example}
Here is a finite calculation illustrating the separation.
For this calculation alone take \(m=3000,\ell=17,\kappa=19\),
\(N=38798760\), \(M=1,t=0,a=6\), and
\(c_1=7,c_2=11\). We have reduced \(N\) and \(\ell\)
to check congruences without constructing a full entry.
With \(\eta_1=\eta_2=0\) the results are
\[
\begin{array}{c|r|r|r|r}
 c & P & x & q & H_c\bmod q^2\\ \hline
 7&31&139&673&250356\\
 11&41&285&829&193986
\end{array}
\]
For example \(f_{3000}\) has roots \(212,297,472\)
modulo 673. Substituting into the three factors gives
\(H_7\equiv0\bmod673\), and the lift has
\(250356=372\cdot673\). In the other test
\(193986=234\cdot829\). Each radicand is congruent to
its \(H_c\) modulo the indicated prime square. The sums
of the two signed roots with second coefficient 17
give residues \(18,52,237,271\bmod289\). These verify
separation in this instance. The small primes do not
implement the large-prime requirements in the proof.
\end{example}

\begin{corollary}\label{cor:field120f}
For the same computable totally real multiquadratic field
\(L\), put
\[
 \mathcal D_4=\{z\in\mathcal O_L:[\mathbb Q(z):\mathbb Q]=4\}.
\]
For \(r=3,4,5\), every computably enumerable subset of
\(\mathbb N\) has a finite-fold representation of degree
\(36\) in the unknowns on \(\mathbb Z^{r-1}\times\mathcal D_4\).
Enlarging the last domain to \(\mathcal O_L\) does not add
solutions. For every finite extension of \(L\), the
corresponding same-ring assertion over its ring of integers
holds with degree \(84\).
\end{corollary}
\begin{proof}
Use \(E=\mathbb Q,S=\varnothing\) for the mixed assertion.
For the last assertion write the finite extension as \(EL\)
by taking the field generated over \(\mathbb Q\) by finitely
many generators over \(L\), and use \(S=\varnothing\).
For either assertion take a program printing just one output
on acceptance and none otherwise.
\end{proof}
\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.

\begingroup\small
\begin{thebibliography}{99}
\bibitem{SX} Z.-W. Sun and J. Xie.
\href{https://hexagonmath.org/pdf/2612.00568v1}{On Hilbert's tenth problem with 4 or 5 unknowns}.
Hexagon preprint 2612.00568v1, 6 December 2026.
\bibitem{Shanks118} D. Shanks.
The simplest cubic fields.
\emph{Math. Comp.} \textbf{28} (1974), 1137--1152.
\href{https://doi.org/10.1090/S0025-5718-1974-0352049-8}{doi:10.1090/S0025-5718-1974-0352049-8}.
\bibitem{Hoshi118} A. Hoshi.
On correspondence between solutions of a family of cubic Thue
equations and isomorphism classes of the simplest cubic fields.
\emph{J. Number Theory} \textbf{131} (2011), 2135--2150.
\href{https://doi.org/10.1016/j.jnt.2011.05.001}{doi:10.1016/j.jnt.2011.05.001}.
\bibitem{Faltings101} G. Faltings.
\href{https://doi.org/10.1016/B978-0-12-197270-7.50012-7}{The general case of S. Lang's conjecture}.
In \emph{Barsotti Symposium in Algebraic Geometry},
Perspect. Math. \textbf{15}, Academic Press, 1994, 175--182.
\bibitem{ABP} P. Alvanos, Yu. Bilu and D. Poulakis.
\href{https://arxiv.org/abs/0907.2097}{Characterizing algebraic curves with infinitely many integral points}.
arXiv:0907.2097, 2009. See \S1 for Siegel's theorem.
\bibitem{GY36} K. Gy\H ory and K. Yu.
\href{https://doi.org/10.4064/aa123-1-2}{Bounds for the solutions of \(S\)-unit equations and decomposable form equations}.
\emph{Acta Arith.} \textbf{123} (2006), 9--41.
\bibitem{Cheb51} J. S. Milne.
\href{https://www.jmilne.org/math/CourseNotes/ANT.pdf}{Algebraic Number Theory}.
Chapters 7--8, inertia groups and the Chebotarev density theorem.
\bibitem{BEG} A. B\'erczes, J.-H. Evertse and K. Gy\H{o}ry.
\href{https://doi.org/10.5486/PMD.2013.5748}{Effective results for hyper- and superelliptic equations over number fields}.
\emph{Publ. Math. Debrecen} \textbf{82} (2013), 727--756, Theorems 2.1 and 2.2.
\bibitem{Comp120} T. Zhu.
\emph{Few variables over the integers and their extensions}.
Research manuscript, version 120, included with this supplement.
\end{thebibliography}
\endgroup
\end{document}